\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Finite Closed Formula for the Correlation Energy of an Arbitrary Two-Electron Density},pdfauthor={Brendan A. Smith}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Ec}{E_{\mathrm c}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\head}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\newtheorem{lemma}{Lemma}
\newtheorem*{mainthm}{Theorem}
\begin{document}
\begin{center}
{\Large\bfseries A Finite Closed Formula for the Correlation Energy\\[3pt]
of an Arbitrary Two-Electron Density\par}
\medskip
{\large\href{https://orcid.org/0000-0003-3460-9984}{Brendan A. Smith}}\quad
{\small\itshape Independent Researcher}
\end{center}

\begin{abstract}
For every nonnegative density of mass two whose square root lies in
\(H^1(\mathbb R^3)\), we express the nonmagnetic Coulomb singlet
correlation energy by a fixed number of finite-dimensional integrals.
We assume neither spatial symmetry nor that the density is a ground-state
density. A marginal correction converts a dense family of trial amplitudes
into upper bounds at the prescribed density. The probability that a bound
falls below a given energy detects the constrained infimum.
We prove the identity in Lean and explain why finite sampling can miss
the threshold.
\end{abstract}

\section{The identity}
In atomic units take any \(n\ge0\) with \(\int_{\R^3} n=2\) and
\(q=\sqrt{n/2}\in H^1(\R^3)\).
For \(X=(x,y)\in\R^6\) write \(W(X)=|x-y|^{-1}\) and set
\[
 K[v]=\int_{\R^3}|\nabla v|^2,\qquad K=K[q],\qquad
 J=\iint W(x,y)q(x)^2 q(y)^2\dd x\dd y .
\]
The singlet constrained search \cite{levy,lieb} is
\begin{equation}\label{eq:search}
 F[n]=\inf_{\Psi}\{T[\Psi]+V[\Psi]\},\quad
 T[\Psi]=\tfrac12\int_{\R^6}|\nabla\Psi|^2,\quad V[\Psi]=\int_{\R^6} W|\Psi|^2 ,
\end{equation}
over symmetric \(\Psi\in H^1(\R^6;\C)\) with
\(\int|\Psi(x,y)|^2\dd y=q(x)^2\) almost everywhere.
The doubly occupied orbital \(q\) has internal energy \(K+J\), with \(J\)
half the Hartree energy of \(n\). We use the density-functional convention
\(\Ec[n]=F[n]-K-J\) \cite{gross}. This fixes the product reference even on
disconnected supports, where kinetic minimizers may be degenerate.

\begin{mainthm}
For the trials and law \(\rho\) of Section~\ref{sec:trials} and the score
\(U_\theta\) of \eqref{eq:score}, define
\[
 D(e)=\int h(e-U_\theta)\dd\rho(\theta),\qquad
 h(t)=\frac{t_+}{1+t_+},\qquad t_+=\max(t,0).
\]
For every density above,
\begin{equation}\label{eq:formula}
 \boxed{\displaystyle
 \Ec[n]=-\int_K^{K+J}\!\int_0^1
        \frac{D(e)}{(1-s+sD(e))^2}\dd s\dd e .}
\end{equation}
\end{mainthm}
\noindent
Here a finite closed formula allows exact Lebesgue integration with fixed
dimensions and nesting depth. Its only density data are \(q\) and its weak
gradient, both determined almost everywhere by \(n\). No minimizing state
or external potential enters the right side. Values on the diagonal \(x=y\) and at \(s=1\) when
\(D(e)=0\) may be set to zero.

\newpage
\section{A dense family with a fixed number of parameters}\label{sec:trials}
Let \(\theta\) have the product law \(\rho\) of unit-rate exponentials
\(R,C,\eta,\ell,\omega,m,\epsilon,z_0,\ldots,z_6\) and uniforms \(r,c\) on
\((0,1)\). It has full support. The idle coordinate \(m\) is retained
to match the formalization. For \(X\in\R^6\) put
\begin{align*}
 \sigma_r(t)&=t-\frac1\pi\arctan
 \frac{r\sin(2\pi t)}{1+r\cos(2\pi t)},\\
 S(X)&=\sin\!\left(\omega\exp\!\left(7z_0+
                    \sum_{i=1}^6 z_i\sigma_r(\ell X_i)\right)\right),\\
 \phi_\eta(X)&=\prod_{i=1}^6\frac{35}{32\eta}
             \left(1-X_i^2/\eta^2\right)_+^3,\\
 f(X)&=C\int_{[-R,R]^6}\phi_\eta(X-Z)(1+S(Z))\dd Z
                        +\epsilon e^{-|X|^2}.
\end{align*}
Write \(g(x,y)=(f(x,y)+f(y,x))/2\) and \(\psi_\theta=g/\norm g_2\).
The Gaussian makes every row nonzero. The kernel is \(C^2\) with unit mass.

\begin{lemma}\label{lem:dense}
For fixed \(c\), the trials approximate every nonnegative symmetric
\(u\in H^1(\R^6)\) of unit \(L^2\) norm in \(H^1\). The trial map is continuous
in the same norm.
\end{lemma}

\begin{proof}
One frequency carries an entire finite table.
Compare the fixed-size approximants of Yarotsky~\cite{yarotsky} and the digit
extraction of Shen, Yang and Zhang~\cite{shen}.
Off half-integers, \(\sigma_r(t)\) tends to the nearest integer as
\(r\uparrow1\). Indeed the arctangent is the argument of \(1+r e^{2\pi i t}\).
For \(X\in[-R,R]^6\), rounding \(\ell X\) gives finitely many cell labels
\(a=(7,k_1,\ldots,k_6)\). For prescribed values \(v_a\in[-1,1]\)
choose \(s_a\in[0,1)\) with \(\sin(2\pi s_a)=v_a\).
Take integers \(B>2\max_{a,i}|a_i|+1\) and \(b\ge2\). The codes
\(M_a=\sum_{i=0}^6 a_iB^i\) are distinct by translating the signed
digits to ordinary base-\(B\) digits. With \(M_*=\min_a M_a\) set
\[
 d_a=M_a-M_*,\quad t=1+\sum_a\lfloor b s_a\rfloor b^{-d_a-1},
 \qquad z_i=B^i\log b,\quad \omega=2\pi t b^{-M_*}.
\]
On cell \(a\) the limiting phase is \(2\pi t b^{d_a}\). The fractional
part of \(t b^{d_a}\) and \(s_a\) have the same first base-\(b\) digit.
Thus the sine error is at most \(2\pi/b\). Dominated convergence allows
\(r<1\). Refining the grid gives arbitrary \(L^1\) accuracy for continuous
targets in \([-1,1]\) by uniform continuity.

By symmetric cutoff, positive mollification and normalization, it suffices
to approximate smooth compactly supported \(u\). Enclose its support in the box and choose
\(2C\ge\norm u_\infty\). First choose \(\eta\) so that \(\phi_\eta*u\)
approximates \(u\) in \(H^1\). Fit \(u/C-1\) by \(S\) on the box.
The resulting \(H^1\) error after convolution and scaling is at most
\(C\norm{\phi_\eta}_{H^1}\norm{S-(u/C-1)}_{L^1(\mathrm{box})}\).
Let \(\epsilon\) be small, symmetrize and normalize.
For continuity, the box indicators converge almost
everywhere as \(R\) varies. Thus the raw inputs, extended by zero, vary
continuously in \(L^1\) by dominated convergence. The kernels vary
continuously in \(H^1\) for \(\eta>0\), so the same convolution estimate
applies.
\end{proof}

\newpage
\section{The cost of restoring a marginal}\label{sec:repair}
Suppress \(\theta\) and let \(p(x)=\norm{\psi(x,\cdot)}_{L^2_y}\). For \(0<c<1\) put
\[
 \alpha=\min(p,cq),\qquad \beta=\sqrt{q^2-\alpha^2},\qquad
 \delta=1-\norm\alpha_2^2 .
\]
The score uses only the trial and the prescribed orbital.
\begin{equation}\label{eq:score}
 U_\theta=T[\psi]+V[\psi]-K[p]+K[\alpha]+K[\beta]+2\sqrt{2K\delta}.
\end{equation}
Its key feature is the subtraction of the trial's marginal kinetic energy.

\begin{lemma}\label{lem:upper}
For every parameter choice, \(F[n]\le U_\theta\).
\end{lemma}
\begin{proof}
Put \(a=\alpha/p\). Retain the fraction \(a^2\) in each coordinate with
a strict cutoff \(c<1\). Compare the marginal overlap of Cotar, Friesecke and
Kl\"uppelberg~\cite{cfk}. Complete the deficit by the normalized product
used by Bindini and De Pascale~\cite[Sec.~2]{bdp}. Explicitly, write
\begin{align*}
 w(x,y)&=a(x)\psi(x,y),&\chi(x,y)&=a(y)w(x,y),\\
 d(x)&=q(x)^2-\int\chi(x,y)^2\dd y,& b&=\int d(x)\dd x .
\end{align*}
Since \(0\le a\le1\), we have \(d\ge\beta^2\) and
\(0<1-c^2\le\delta\le b\le2\delta\). The last inequality follows by
integrating \(1-a(x)^2a(y)^2\le(1-a(x)^2)+(1-a(y)^2)\) against
\(\psi^2\). Hence
\[
 u(x,y)=\sqrt{\chi(x,y)^2+d(x)d(y)/b}
\]
is symmetric with squared row norm \(q(x)^2\).

For the kinetic cost, write \(\psi(x,\cdot)=p(x)v_x\), with
\(\norm{v_x}_2=1\). Since \(p\) is positive and locally bounded away from
zero, differentiation is valid locally. Orthogonality of \(v_x\) and its
derivatives gives
\[
 \int|\nabla_x w|^2
 =K[\alpha]+\int\alpha(x)^2\norm{\nabla_x v_x}_2^2\dd x
 \le K[\alpha]+T[\psi]-K[p].
\]
Here \(T[\psi]=\int|\nabla_x\psi|^2\) by symmetry.
Taking a Hilbert-space norm contracts the Sobolev gradient.
Apply this to \(\sqrt d\), the row norm of
\((\beta(x),\sqrt{1-a(\cdot)^2}\,w(x,\cdot))\) in \(\R\oplus L^2\),
and then to \(u\). The weights \(1-a(y)^2\) and \(a(y)^2\) add to one, giving
\[
 T[u]\le\int|\nabla_x\chi|^2+K[\sqrt d]
 \le K[\beta]+\int|\nabla_x w|^2 .
\]
These estimates also give global \(H^1\) regularity by symmetry.

Finally \(\chi^2\le\psi^2\). Since \(d\le q^2\), Cauchy--Schwarz and
the translated Hardy inequality give, uniformly in \(y\),
\[
 \int \frac{d(x)}{|x-y|}\dd x
 \le\sqrt b\,\norm{q/|\cdot-y|}_2\le 2\sqrt{bK}.
\]
Average against \(d(y)/b\) and use \(b\le2\delta\).
\end{proof}

\newpage
\section{Sharpness and integration}
\begin{proof}[Proof of the theorem]
Write \(F=F[n]\). Taking \(|\Psi|\) preserves the marginal and interaction
and cannot increase the kinetic energy. The row norm inequality and
the trial \(q\otimes q\) give \(K\le F\le K+J\).
By Hardy's inequality \(\norm{Wv}_2\le2\norm{\nabla_x v}_2\). Factoring a
difference of squares gives continuity of \(V\) under strong \(H^1\)
convergence of real amplitudes.

Two continuity facts control the kinetic terms. First the row norm maps
\(H^1(\R^6)\) continuously to \(H^1(\R^3)\). For real rows,
\(\partial_i p=\langle\psi/p,\partial_i\psi\rangle_{L^2_y}\) on \(p>0\)
and zero elsewhere. For \(\psi_j\to\psi\), the contribution from
\(\partial_i(\psi_j-\psi)\) tends to zero by contraction. For the changing
unit rows, pass to a subsequence with almost everywhere convergence in
\(L^2_y\) and use dominated convergence against \(\partial_i\psi\).
On zero rows this derivative vanishes almost everywhere by scalar locality
in a countable basis. Every subsequence admits this argument.

Second, \((p,q)\mapsto(\alpha,\beta)\) on the closed positive quadrant is
Lipschitz, locally uniformly for \(0<c<1\). On \(p<cq\) its gradients are
\(\nabla p\) and \((q\nabla q-p\nabla p)/\beta\), where
\(\beta\ge q\sqrt{1-c^2}\). Elsewhere they are \(c\nabla q\) and
\(\sqrt{1-c^2}\nabla q\). On \(p=cq>0\) the formulas agree almost
everywhere by locality. At common zeros both gradients vanish by locality.
Thus strong \(H^1\) convergence, even for varying \(c\to c_0\in(0,1)\),
passes through this map by the same subsequence argument with bounded
coefficients. In particular \(U_\theta\) is continuous.

For any nonnegative feasible \(u\), take trials converging to \(u\)
by Lemma~\ref{lem:dense} with \(c\) fixed. Then \(p\to q\),
\(\alpha\to cq\), and \(\beta\to\sqrt{1-c^2}\,q\) strongly in \(H^1\).
The three marginal kinetic terms cancel in the limit, so
\[
 U_\theta\longrightarrow T[u]+V[u]+2\sqrt{2K(1-c^2)} .
\]
Let \(c\uparrow1\), then take the infimum over \(u\).
Lemma~\ref{lem:upper} gives the opposite inequality. Hence
\[
 F=\inf_\theta U_\theta,\qquad
 D(e)>0\ \Longleftrightarrow\ \rho\{U_\theta<e\}>0\
       \Longleftrightarrow\ e>F ,
\]
since a strict inequality persists on an open set of positive measure.
Here \(D\) is a bounded deviation integral \cite{chen}.
For \(d>0\) the derivative of \(sd/(1-s+sd)\) is \(d/(1-s+sd)^2\).
Thus the inner integral in \eqref{eq:formula} is one when \(e>F\)
and zero otherwise. The outer integral with its sign is \(F-K-J\).
\end{proof}

\head{Formal verification.}
The Lean~4.36.0 theorem
\texttt{Coulomb.Model.density\_formula\_sobolev}
in the \href{https://doi.org/10.5281/zenodo.25263923}{archived Lean sources} proves \eqref{eq:formula}. The proof recovers
weak derivatives from \(L^2\) difference quotients and conversely,
then compares the infima over complex symmetric amplitudes and real
nonnegative representatives. It also establishes integrability at each
level of \eqref{eq:formula} and independence of the representatives of
\(n\) and \(\nabla q\). The development uses mathlib and
Miguel A. L. Marques's
\href{https://github.com/hyllios/lean_dft/blob/9e2c519f23e63acca235282fe4bdde86add53ca4/ForMathlib/Analysis/Hardy.lean}{formalization of Hardy's inequality}.
OpenAI's ChatGPT and Codex assisted with the derivation, Lean proofs,
verification and writing.

\newpage
\section{What finite sampling loses}
If \(\rho\) is replaced by a fixed finite rule of positive weights, the
same positivity test returns exactly
\(\min\{K+J,\min_j U_{\theta_j}\}-K-J\).
The following estimate quantifies the difficulty of resolving the
threshold with the original law. We give it as a hand proof
separate from the formalized theorem.

\head{Proposition.}
For \(F=F[n]\) and \(t>0\), \(D(F+t)\le t^3/[12(\sqrt2-1)^2K]\).

\begin{proof}
For smooth compactly supported \(q\), integration along rays gives
\[
 |q(y+r\nu)|^2\le r^{-1}\int_r^\infty
       |\nabla q(y+s\nu)|^2 s^2\dd s .
\]
Integrating over \(B_R(y)\) and passing by density to \(H^1\) gives
\(\int_{B_R(y)}q^2\le KR^2/2\). Hence \(K>0\) and, with \(d,b\)
as in Lemma~\ref{lem:upper}, layer integration gives
\[
 \int\frac{d(x)}{|x-y|}\dd x
 \le \int_0^\infty\min\{b,K/(2s^2)\}\dd s
 =\sqrt{2Kb}\le 2\sqrt{K\delta}.
\]
Average against \(d(y)/b\). Subtracting this cost from the penalty in
\eqref{eq:score} gives \(U_\theta-F\ge L\sqrt\delta\ge L\sqrt{1-c^2}\)
with \(L=2(\sqrt2-1)\sqrt K\). Since \(h(t)\le t_+\) and \(c\) is uniform,
\[
 D(F+t)\le\int_0^1(t-L\sqrt{1-c})_+\dd c
 \le\int_0^\infty(t-L\sqrt v)_+\dd v=\frac{t^3}{3L^2}.\qedhere
\]
\end{proof}

\end{document}